\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\definecolor{rowtone}{RGB}{155,64,12}
\definecolor{otherrow}{RGB}{15,68,99}
\usepackage[colorlinks=true,allcolors=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Poissonian Prime Rotations on a Set of Full Hausdorff Dimension},pdfauthor={Zhongpai Gao}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\dist}[1]{\lVert #1\rVert}
\newcommand{\fr}[1]{\langle #1\rangle}
\newcommand{\Pp}{\mathcal P}
\newcommand{\Ex}{\mathcal E}
\newcommand{\Ss}{\mathfrak S}
\newcommand{\bh}{\mathbf h}

\newcommand{\dH}{\dim_{\rm H}}
\newcommand{\BA}{\mathrm{Bad}}
\newcommand{\DD}{\mathcal D}
\newcommand{\OO}{\mathcal D_0}
\DeclareMathOperator{\lcm}{lcm}
\allowdisplaybreaks
\title{\vspace{-1.5em}Poissonian Prime Rotations on a Set\\of Full Hausdorff Dimension}
\author{Zhongpai Gao}
\date{25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Mark the prime multiples of a fixed angle on a circle. For almost
every angle, even the number of close pairs per point fails to follow the
Poisson prediction. We prove that the angles for which the prediction
holds at every order, along the full sequence of sample sizes,
form a set of Hausdorff dimension one. For these angles the normalized
gaps have an exponential limiting distribution.

We also give an arithmetic test. Outside one exceptional set of zero
Hausdorff measure for an explicit gauge, a fixed order has the
Poisson limit exactly when
$q\log q\,\|q\alpha\|/(q/\varphi(q))^2$ tends to infinity.
Here $\alpha$ is the angle in turns. Decreasing the exponent two
misses a set of counterexamples of dimension one. Among badly
approximable angles, the failure sets for pairs and triples have
dimension at most $26/27$ and $53/54$, respectively. Under the
Riemann hypothesis for Dirichlet $L$-functions the bounds improve
to $1/2$ and $3/4$. The golden ratio remains undecided.
\end{abstract}

\section{Which rotations look random?}

A short arc containing, on average, one point gives a simple test of
randomness. For independent uniform points it is empty about $37\%$ of
the time. Does the same hold when the points are obtained by rotating
through a fixed angle and keeping only the prime steps? The choice of
angle matters. A good rational approximation can force many primes
into the same narrow arcs, even when the points are uniformly
distributed on the scale of the whole circle.

Let $p_j$ be the $j$th prime. Write $\fr{x}\in[-1/2,1/2)$ for the
representative of $x$ modulo one and $\dist{x}=|\fr{x}|$. For a
bounded box $B\subset\R^{k-1}$, $k\ge2$, put
\begin{equation}\label{corr}
 R_k(N,B;\alpha)=\frac1N
 \sum_{1\le j_1,\ldots,j_k\le N}^{*}
 \ind_B\!\left(\big(N\fr{(p_{j_i}-p_{j_1})\alpha}\big)_{i=2}^k\right).
\end{equation}
The star means that the indices are distinct. The order matters.
We take $\alpha$ irrational in $(0,1)$ throughout. Let $\Pp_k$ be
the set on which \eqref{corr} tends to the volume $|B|$ for every
such box as $N\to\infty$. We write $\Pp_\infty=\bigcap_{k\ge2}\Pp_k$.
Symmetry shows that for pairs it suffices to test $[-s,s]$, with
limit $2s$ for every $s>0$. The choice of endpoints is immaterial
by approximation.

Walker \cite{Walker} proved that $\Pp_2$ has Lebesgue measure zero.
How large can the set of successful rotations be if we require
the limit at every order?

\begin{theorem}\label{full}
We have $\dH\Pp_\infty=1$. For every $\alpha\in\Pp_\infty$ the
counts in finitely many disjoint bounded intervals, in units of the
mean spacing and seen from a uniform random origin, converge jointly
to independent Poisson variables with means equal to their lengths.
The proportion of circular gaps exceeding $s$ mean spacings tends
to $e^{-s}$ for each fixed $s>0$.
\end{theorem}

The following test explains how the arithmetic of a denominator
affects these limits. Write $F(q)=q/\varphi(q)$, where $\varphi$ is
Euler's totient, and define
\begin{equation}\label{D}
 \alpha\in\DD \quad\Longleftrightarrow\quad
 \frac{q\log q\,\dist{q\alpha}}{F(q)^2}\longrightarrow\infty
 \qquad (q\to\infty).
\end{equation}
For example, if the continued fraction digits are bounded, the test
holds. In general the test is equivalent to
\begin{equation}\label{CF}
       a_{j+1}F(q_j)^2=o(\log q_j),
\end{equation}
where $q_j$ is the denominator just before the digit $a_{j+1}$.

\begin{theorem}\label{test}
Let $g(r)=r\exp((\log\log(1/r))^6)$ for sufficiently small $r>0$.
There is a set $\Ex$ with $\mathcal H^g(\Ex)=0$ such that
\[
  \alpha\notin\Ex \quad\Longrightarrow\quad
   \big(\alpha\in\Pp_k\ \Longleftrightarrow\
   \alpha\in\DD\ \Longleftrightarrow\ \alpha\in\Pp_\infty\big)
                   \qquad(k\ge2).
\]
For every irrational $\alpha$, membership in any $\Pp_k$ requires
$q\log q\,\dist{q\alpha}\to\infty$.
\end{theorem}

Here $\mathcal H^g$ is Hausdorff measure with cost $g(r)$ for a
covering interval of diameter $r$. A Lebesgue-null exception would
give little information, since the test itself holds on a null set.
We construct a measure supported on $\DD$ which gives zero mass to
every $\mathcal H^g$-null set. Proposition~\ref{sharp} shows that a
single set of dimension one passes all the tests with smaller
nonnegative powers of $F$ but has unbounded counts at each order.

A separate argument gives dimension bounds for pairs and triples.
Write $\BA=\{\alpha:\inf_{q\ge1}q\dist{q\alpha}>0\}$ for the badly
approximable numbers. For sets $A,B$, $A\triangle B$ denotes their
symmetric difference.

\begin{theorem}\label{small}
The exceptional sets satisfy the following bounds.
\[
\begin{array}{lcc}
\toprule
 &\dH(\Pp_2\triangle\DD)&\dH(\Pp_3\triangle\DD)\\
\midrule
\text{Without a zero hypothesis}&\le 26/27&\le 53/54\\
\text{Assuming Dirichlet GRH}&\le 1/2&\le 3/4\\
\bottomrule
\end{array}
\]
In particular $\dH(\BA\cap\Pp_2\cap\Pp_3)=1$.
\end{theorem}

The second line is stated conditionally on the Riemann hypothesis
for primitive Dirichlet $L$-functions, including $\zeta$. The
Dedekind zeta result stated in the OpenAI preprint \cite{OpenAI}
would suffice. Indeed, the zeta function of the cyclotomic field of
conductor $d$ contains each primitive Dirichlet factor of conductor
$d$, and all factors are holomorphic in the open strip.
Only Section~\ref{sec:grh} uses this hypothesis.

\subsection*{Relation to earlier work}
Hauke \cite[Theorem 1 and p.~4]{Hauke} proves Poisson correlations for
rotations sampled at rough integers and conjectures them at the primes
for every badly approximable multiplier. Hauke pinpoints the need to average prime pairs over the few
differences $h$ for which $\dist{h\alpha}$ is small
\cite[pp.~4--5]{Hauke}. Theorem~\ref{small} bounds the exceptional
sets in that conjecture at orders two and three.
Theorem~\ref{full} gives a single set of angles for all orders.
Its construction allows unbounded digits. The exceptional set
of Theorem~\ref{test} could contain all of $\BA$, since
$\mathcal H^g(\BA)=0$ as we show in Section~\ref{sec:dim}.
Even the pair limit at the golden ratio remains open here.

Aistleitner, Larcher and Lewko \cite[Theorem 1]{ALL} give dimension
bounds when the additive energy of the first $N$ integers of a
sequence is $O(N^{3-\eps})$. For the primes that hypothesis fails.
Indeed, there are $N^2$ ordered differences in a range of length
$O(N\log N)$, so the sum of the squared multiplicities is at least
a constant times $N^3/\log N$. Lachmann and Technau \cite{LT}
construct sequences for which pair correlation fails on sets of
dimension one. Our question is how large the set of success can be
for the primes despite almost sure failure.

Earlier work on the same prime sequence treats typical sample sizes
and rare clusters \cite{GaoB}, or gives lower bounds for prescribed
counts after a gap \cite{GaoM}. The limits here use every sufficiently
large sample size for each multiplier under consideration.
Borda \cite{Borda} obtains Diophantine tests for pair correlations in
two random sampling models. Here the sampling set is fixed, and its
residue classes affect the test.

\subsection*{How the proof works}
For a concrete example, every prime greater than five lies in
one of just eight residue classes modulo $30$. If $\alpha$ is close
to $b/30$, primes in the same class have nearby marks. For a
general denominator $q$ there are $\varphi(q)$ classes coprime
to $q$. At the sample sizes where this matters, a two-dimensional
lattice puts differences from the same class on a single row. We first prove that shifts on
different rows give the full predicted main term. A sieve bounds
the remaining shifts from above. In the reverse direction a count
inside the residue classes gives a lower bound without a prime-pair
asymptotic.

How do we pass from predicted counts to actual primes? Each lattice
basis gives an error. Averaging the errors could hide large deviations
of opposite signs. In Lemma~\ref{most} we choose a sign for each
basis so that we can add the absolute errors and apply Leng's
estimate \cite{Leng}. Each basis with a large error accounts for
only a short interval of angles. For pairs and triples we use a
different approximation due to Green \cite{Green}. It gives a power
saving, and two independent differences determine the basis. Together
these facts give the dimension bounds in Theorem~\ref{small}.

\section{Two ways to detect crowding}\label{sec:geometry}

Write $\OO$ for the set defined by $q\log q\,\dist{q\alpha}\to\infty$.
We use $e(t)=\exp(2\pi i t)$ and natural logarithms. Throughout,
\[
       N=\pi(X),\qquad L=\log X,\qquad Y=X/N\sim L .
\]

\begin{lemma}\label{weak}
Condition \eqref{CF} is equivalent to \eqref{D}, and
$\Pp_k\subset\OO$ for every $k\ge2$.
\end{lemma}
\begin{proof}
The continued fraction inequalities give
$(a_{j+1}+2)^{-1}<q_j\dist{q_j\alpha}<a_{j+1}^{-1}$.
If \eqref{D} fails along $n\to\infty$, pass to a sequence with
$n\dist{n\alpha}\ll F(n)^2/\log n=o(1)$. We used the elementary
bound $F(n)\ll\log\log(10n)$, obtained by splitting the Euler product
at $\log(10n)$ and applying Mertens' theorem. Reducing the nearest
fraction with denominator $n$ gives a convergent $b/q$ by Legendre's
criterion. With $n=mq$ we have $q\to\infty$,
$n\dist{n\alpha}=m^2q\dist{q\alpha}$ and $F(n)\le m F(q)$. Thus the
quotient in \eqref{D} is bounded along these convergents too. The
same argument applies with $F$ replaced by $1$.

For the second assertion we adapt the rational approximation
argument of Borda \cite[Lemma 8]{Borda} to the growth of the primes.
Suppose $q\log q\,\dist{q\alpha}\le C$ infinitely often.
Fix $m>100(C+1)$ and use $X=q\log q/m$. Then $N/q\to1/m$.
If $b$ is nearest to $q\alpha$, each difference $|h|\le X$
satisfies $|h\alpha-hb/q|\le C/(mq)<1/(100q)$. Its distance
to the nearest integer is therefore either at most $1/(100q)$ or
at least $99/(100q)$. For large $q$ no scaled difference belongs
to $[1/(3m),1/(2m)]$. Taking this as the first side of a box of
positive volume excludes the limit in \eqref{corr} at every order.
\end{proof}

\subsection{Rows of the difference lattice}
For the rest of the proof assume $\alpha\in\OO$. Consider
\[
       \Gamma=\{(h/X,N(h\alpha-b)):h,b\in\Z\}.
\]
Its fundamental area is $1/Y$. Let $w_1$ be a shortest nonzero
vector, corresponding to $(q,b)$ with $q>0$, and put
\[
       \lambda=|w_1|,\qquad T=1/\lambda,\qquad R=Y\lambda.
\]
In a bounded region $T$ controls how many positions fit along a
row, while $R$ controls how many rows meet the region.

\begin{lemma}\label{basis}
For all sufficiently large $X$ there is a basis $w_1,w_2$ of
$\Gamma$, corresponding to $(q,b),(r,c)$, with
\begin{gather}
 |qc-rb|=1,\qquad X/L^3\le q\le X,\qquad 1\le r\le X,
       \qquad |w_2|\ll1/R,\label{bas}\\
 TR=Y,\quad T\gg\sqrt Y,\quad R\ll\sqrt Y,\quad R\to\infty .
 \label{sizes}
\end{gather}
If $\alpha\in\DD$ then $F(q)/R\to0$.
A point $u w_1+v w_2$ in a fixed bounded region has
$|u|\ll T$ and $|v|\ll R$. For a fixed modulus $d$ and continuous
compactly supported function $W$ we have, for any residue $a$,
\begin{equation}\label{riemann}
 \frac1Y\sum_{u q+v r\equiv a\bmod d} W(u w_1+v w_2)
     \ \longrightarrow\ \frac1d\int_{\R^2} W.
\end{equation}
The same holds for bounded Riemann integrable functions of bounded
support and for products of these lattices with separate residues.
\end{lemma}

\begin{proof}
The area bound for a shortest lattice vector gives
$\lambda\ll Y^{-1/2}$. Thus $b$ is the nearest integer to $q\alpha$
and $q\to\infty$. We have
\[
 R^2\ge 2Yq\dist{q\alpha},\qquad
 \dist{q\alpha}\le\lambda/N .
\]
Since $\log q\le L$ for large $X$, the first inequality gives the
claims about $R$ in both cases. The second and
$q\dist{q\alpha}\ge1/L$ give the lower bound on $q$.
The shortest vector is primitive. Complete it to a basis and subtract
a multiple of $w_1$ so that the parallel component of $w_2$ is at most
$\lambda/2$ in absolute value. The perpendicular component has length
$1/R$. Thus $|r|\ll X/R=o(X)$ and $r=0$ would force $q=1$.
A possible sign change gives \eqref{bas}. Projection on the perpendicular and then
the parallel direction gives the coordinate bounds, using $R\ll T$.
For each residue pair $(u,v)$ modulo $d$ the mesh is $O(d/R)$ and the
cell area is $d^2/Y$. Exactly $d$ pairs give the required residue,
since $(q,r)=1$. Riemann sums prove \eqref{riemann}.
\end{proof}

Here and below one can choose either shortest vector in a tie.
For a fixed box $B$ let $\mathcal A(B)$ consist of distinct integer
shifts $\bh=(0,h_2,\ldots,h_k)$ with $|h_i|\le X$ and
$(N\fr{h_i\alpha})_{i=2}^k\in B$. Each gives unique lattice coordinates
$z_i=(u_i,v_i)$ for $(h_i/X,N\fr{h_i\alpha})$, with $z_1=(0,0)$.
Conversely the bounded region specifies the nearest integer when
$N$ is large. There are $O_{B,k}(Y^{k-1})$ tuples. We call the
$v_i$ their row indices. On writing $t=\#\{v_1,\ldots,v_k\}$, put
\[
   \mathcal A_t(B)=\{\bh\in\mathcal A(B):\#\{v_i\}=t\},\qquad
   [U]_t=Y^{1-k}\sum_{\bh\in\mathcal A_t(B)}U(\bh).
\]
The denominator is always $Y^{k-1}$, even for a rare row pattern.
Figure~\ref{fig:rows} illustrates why the row index matters.

\begin{figure}[tbp]
\centering
\newcommand{\rowpanel}[6]{%
\begin{tikzpicture}[x=3.15cm,y=1.48cm,font=\small]
  \path[use as bounding box] (-1.26,-1.73) rectangle (1.10,1.93);
  \node[font=\small] at (0,1.72) {#1};
  \draw[black!38,line width=.35pt] (-1,-1.4) rectangle (1,1.4);
  \foreach \xx in {-1,0,1}
    \node[below,font=\scriptsize] at (\xx,-1.4) {$\xx$};
  \foreach \yy in {-1.4,0,1.4}
    \node[left,font=\scriptsize] at (-1,\yy) {$\yy$};
  \begin{scope}
  \clip (-1,-1.4) rectangle (1,1.4);
  \foreach \vv in {#6}{
    \ifnum\vv=0
      \draw[rowtone!70,line width=.85pt]
        ({\vv*#4-9*#2},{\vv*#5-9*#3}) -- ({\vv*#4+9*#2},{\vv*#5+9*#3});
    \else
      \draw[otherrow!48,line width=.4pt]
        ({\vv*#4-9*#2},{\vv*#5-9*#3}) -- ({\vv*#4+9*#2},{\vv*#5+9*#3});
    \fi
  }
  \end{scope}
  \foreach \vv in {#6}{
    \foreach \uu in {-9,...,9}{
      \pgfmathsetmacro{\xx}{\uu*#2+\vv*#4}
      \pgfmathsetmacro{\yy}{\uu*#3+\vv*#5}
      \pgfmathtruncatemacro{\isin}{(abs(\xx)<1.0001)&&(abs(\yy)<1.4001)}
      \ifnum\isin=1
        \ifnum\vv=0
          \ifnum\uu=0
            \draw[draw=black,fill=white,line width=.85pt] (0,0) circle[radius=2.5pt];
          \else
            \fill[rowtone] (\xx,\yy) ++(0,2.6pt) -- ++(2.6pt,-2.6pt)
                         -- ++(-2.6pt,-2.6pt) -- ++(-2.6pt,2.6pt) -- cycle;
          \fi
        \else
          \fill[otherrow] (\xx,\yy) circle[radius=1.95pt];
        \fi
      \fi
    }
  }
\end{tikzpicture}}
\rowpanel{$\alpha=(\sqrt5-1)/2$}{0.26066351}{(-0.38213908)}{0.42180095}{0.23617494}{-2,-1,0,1,2}
\hspace{.5em}
\rowpanel{$\alpha=11/30+\sqrt2/20000$}{0.14218009}{0.09970206}{0.80094787}{(-1.00501175)}{-1,0,1}
\caption{Candidate differences before counting primes. With $X=211$
and $N=47$, both panels show the same window in
$(h/X,N\fr{h\alpha})$. Each contains 24 nonzero shifts.
The row through zero (diamonds) contains six on the left and
fourteen on the right. On the right these are the nonzero
multiples of 30. The open circle is the excluded shift $h=0$.}
\label{fig:rows}
\end{figure}
\subsection{A lower bound on the row through the origin}

\begin{lemma}\label{pigeon}
Suppose $\alpha\in\OO\setminus\DD$. For each fixed
$k\ge2$ there are $s>0$ and a sequence $X\to\infty$ along which
the tuples
in $\mathcal A_1([-s,s]^{k-1})$ contribute at least one to
\eqref{corr}. Here $s$ may depend on $k$. The sequence can be
taken from the grid
\begin{equation}\label{grid}
                X_j=\lfloor\exp(\sqrt j)\rfloor .
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{weak} choose convergents $b/q$ with
$A=q\log q\,\dist{q\alpha}\to\infty$ and $\sqrt A\le C F(q)$.
Fix $k\ge2$ and $H>4k(C+1)$ and use a grid point
$X\sim H q\log q/\sqrt A$, possible since successive ratios tend
to one. Since $A\ll F(q)^2\ll(\log\log q)^2$, we have $\log X\sim\log q$, $N\sim Hq/\sqrt A$ and
\[
       N(X/q)\dist{q\alpha}\to H^2,\qquad
       N/\varphi(q)\sim H F(q)/\sqrt A .
\]
The vector of $(q,b)$ has squared length
$\sim(H^{-2}+H^2)A/(\log q)^2=o(1/Y)$.
It is primitive and hence shortest, since an independent vector
of no greater length would span area less than $1/Y$.
Every prime difference divisible by $q$ thus lies on row zero in
the window $s=2H^2$. In fact its multiple of $b$ gives the nearest
integer by the first limit.

Let $M=N-O(\log q)$ count the primes up to $X$ coprime to $q$.
A reduced residue class with $m$ primes supplies at least
$(m-k+1)_+^k$ ordered tuples of distinct primes. By convexity the
total number in these classes is at least
\begin{equation}\label{pigeoncount}
             \varphi(q)\big(M/\varphi(q)-k+1\big)_+^k .
\end{equation}
Since $M/\varphi(q)>4k$ eventually and $M/N\to1$, this exceeds $N$.
\end{proof}

The square in \eqref{D} comes from balancing two scales. At the
chosen sample size $N$ is of order $q/\sqrt A$, whereas only
$q/F(q)$ regular classes are available. To use this surplus to
disprove the limit we still need the tuples on distinct rows to
give the whole box volume, which for pairs is $2s$.

\section{Averaging the predicted prime counts}\label{sec:local}

For $\bh$ as above write $\Delta=\prod_{i<j}|h_i-h_j|$ and
$\nu_p=\#\{h_i\bmod p\}$. Put
\[
 \sigma_p(\bh)=(1-\nu_p/p)(1-1/p)^{-k},\qquad
 \Ss(\bh)=\prod_p\sigma_p(\bh),\qquad
 \Ss_z(\bh)=\prod_{p\le z}\sigma_p(\bh).
\]
Each factor compares the probability of avoiding the forbidden
residues with the prediction from independence. The product
converges since $\nu_p=k$ away from the primes dividing $\Delta$.

The ordinary interval average goes back to Gallagher \cite{Gallagher}.
For rotation windows see Hauke \cite[Theorem 3]{Hauke} on divisibility
and \cite[Proposition 13]{GaoB} for a pair estimate. Here we allow
the lattice to become very thin and keep track of repeated rows. The length available to the first
point, in units of $X$, is
\[
  V(\bh)=\int_{\R}\prod_{i=1}^k\ind_{[0,1]}(x+h_i/X)\,dx
       =\big(1-(\max_i h_i-\min_i h_i)/X\big)_+ .
\]

\begin{lemma}\label{mom}
For each fixed $a\ge1$ and $1\le t\le k$,
\begin{equation}\label{moment}
   [\Ss^a]_t+\sup_z[\Ss_z^a]_t
       \ll_{a,k,B} R^{t-k} F(q)^{a(k-t)} .
\end{equation}
Furthermore,
\begin{equation}\label{meanS}
                     [\Ss V]_k\longrightarrow |B|.
\end{equation}
\end{lemma}

\begin{proof}
Enlarge the coordinate ranges to $|u_i|\le C_B T$ and
$|v_i|\le C_B R$ with $C_B\ge1$. Fix the partition into rows.
Write $v'_1=0,v'_2,\ldots,v'_t$ for their different values. At $p\mid q$,
multiplication by $r$ is invertible modulo $p$. The loss $k-\nu_p$
is at most $k-t$ plus the number of pairs of these $t$ values
congruent modulo $p$. Since $1-\nu_p/p\le(1-1/p)^{\nu_p}$,
\[
  \prod_{p\mid q}\sigma_p
       \le F(q)^{k-t}\prod_{i<j\le t} F(|v'_i-v'_j|).
\]
This also bounds every partial product at these primes. For $p\nmid q$
the same reasoning bounds the product by
$\prod_{i<j} F^{(q)}(|h_i-h_j|)$, where $F^{(q)}$ omits the primes
dividing $q$.

Here is the uniformity needed for a short coordinate range. For
any fixed $b>0$ the mean of $F^{(q)}(|u q+c|)^b$ over the $u$-range,
omitting zeros, is bounded independently of $c$ whenever the nonzero
arguments are at most $O_B(XL^2)$. Indeed, the primes exceeding $L^2$
contribute a factor $1+O_b(1/L)$ by counting prime divisors. For
$p\le L^2$ with $p\nmid q$ put $b_p=(1-1/p)^{-b}-1\ll_b1/p$.
Expanding over squarefree divisors supported on these primes gives
the upper bound, up to a constant,
\[
 \sum_d\Big(\prod_{p\mid d} b_p\Big)(1/d+1/T)
 \ll_b 1+(\log L)^{O_b(1)}/T\ll_b1 .
\]
Indeed there is just one residue class for $u$ modulo $d$.
For $F(|v'_i-v'_j|)^b$ the corresponding mean is bounded by
expanding over all divisors of nonzero differences, since the
proportion divisible by $d\le 2C_B R$ is $O_B(1/d)$.

Apply H\"older first to the $u$ variables with the rows fixed, and
then to the $t-1$ free row variables. Each difference has a free
coordinate, and one may drop the other exclusions after setting
the factor at zero to zero. The number of choices before exclusions
is $O_{B,k}(T^{k-1}R^{t-1})$. Dividing by $Y^{k-1}$ proves
\eqref{moment}.

For fixed $z$, \eqref{riemann} gives $[\Ss_z V]_k\to |B|$.
Indeed row coincidences remove $O_{B,k}(1/R)$ of the normalized
count. Modulo each prime the mean of $1-\nu_p/p$ is $(1-1/p)^k$,
as one sees by choosing an independent uniform anchor and the
$k-1$ residues. The Chinese remainder theorem gives mean one for
the finite product. For the real integral, first fix $x\in[0,1]$
in the formula for $V$. Each horizontal displacement then has an
interval of length one inside $[-1,1]$, leaving the volume $|B|$
in the vertical variables.

For $z>2k$, the tail of the product is controlled by
\[
  D_z(\bh)=\sum_{p>z}|\sigma_p-1|
   \ll_k 1/z+\sum_{\substack{p>z\\p\mid\Delta}}1/p.
\]
For each $p\nmid q$ up to $L^2$ a collision has normalized count
$O_{k,B}(1/p+1/T)$ by varying a $u$ coordinate. Larger primes
contribute $O_k(1/L)$ pointwise. For $p\mid q$ the rows are
distinct here, so collisions require $p\le 2C_B R$ and have
normalized count $O_{k,B}(1/p+1/R)$. Hence
\[
 [D_z]_k\ll_{k,B} 1/z+\frac{\log\log(10L)}{T}
                 +\frac{\log\log(10R)}{R}+\frac1L .
\]
Use $|\Ss-\Ss_z|\ll_k(\Ss+\Ss_z)\min(1,D_z)$, obtained by taking
logarithms in the tail when $D_z$ is small. The second moment in
\eqref{moment} and Cauchy--Schwarz now give \eqref{meanS} by taking
$X\to\infty$ first and $z\to\infty$ second.
\end{proof}

We record two consequences for use with character sums. They hold
for every $\alpha\in\OO$. For any prime power $d>1$, uniformly in $d$,
\begin{equation}\label{congr}
 [\ind_{d\mid h_i-h_j}]_k\ll_{k,B}1/d+1/R\qquad (i\ne j).
\end{equation}
Indeed $q$ or $r$ is a unit modulo $d$, and the corresponding
coordinate can be varied in the enlarged box. Also, by the ordinary
Riemann sum in Lemma~\ref{basis}, for fixed $\delta>0$,
\begin{equation}\label{near}
 \limsup_{X\to\infty}[\ind_{|h_i-h_j|\le\delta X}]_k
                   \ll_{k,B}\delta .
\end{equation}
By \eqref{moment} these bounds can be used with the weight $\Ss$
at the cost of a square root.

\subsection{An upper bound for actual primes}

Let $P(\bh)$ count integers $n$ for which all $n+h_i$ are primes
in $[1,X]$. The following sieve estimate uses the full local factor,
including when some differences share many small primes.

\begin{lemma}\label{sieve}
Uniformly for distinct integer shifts as above,
\[
          P(\bh)\ll_k \frac{X}{L^k}\Ss(\bh)+X^{1/2}.
\]
\end{lemma}
\begin{proof}
Here are details of the Selberg upper bound in this setting. Take
$z=X^{1/12}$. Values equal to a sieving prime cost at most $kz$.
If a local factor is zero, this already accounts for every possibility.
Otherwise put $g_p=\nu_p/p$ and $b_p=g_p/(1-g_p)$, extended
multiplicatively to squarefree integers. With $G=\sum_{m\le z}^{\rm sf} b_m$
choose weights on squarefree $d\le z$ by inversion of
\[
     \sum_{m\mid d}\lambda_d g_d=\mu(m)b_m/G
            \qquad (m\le z\text{ squarefree}).
\]
The superscript $\rm sf$ restricts a sum to squarefree integers.
Thus $\lambda_1=1$ and $|\lambda_d|\le1/g_d\le d$.
Square the sum of $\lambda_d$ over $d$ dividing
$\prod_i(n+h_i)$. This majorizes the sifted indicator. The main
coefficient is
\[
 \sum_{d,e}\lambda_d\lambda_e g_{\lcm(d,e)}
   =\sum_{m\le z}^{\rm sf}\frac1{b_m}
                  \left(\sum_{m\mid d}\lambda_d g_d\right)^2=1/G ,
\]
by $1/g_m=\sum_{a\mid m}1/b_a$ on squarefree $m$. The
rounding error is $\ll\sum_{d,e\le z}de\,k^{\omega(de)}
\le z^{4+o(1)}$, where $\omega$ counts distinct prime factors.

Take a sufficiently small fixed $\eta=\eta(k)>0$. Under the
normalized weights in $\prod_{p\le z^\eta}(1+b_p)$ the expected
$\log m$ is $\sum_{p\le z^\eta}g_p\log p\le(\log z)/2$.
At least half the weight occurs at $m\le z$. Consequently
$1/G\ll_k \Ss_{z^\eta}/L^k$ by Mertens' theorem. Each omitted factor
is at least $1-O_k(p^{-2})$ for large $X$, so $\Ss_{z^\eta}\ll_k\Ss$.
This proves the bound.
\end{proof}

\subsection{The quantity left to estimate}

For a function $f$ supported in $[1,X]\cap\Z$ use the notation
\[
   A_f(\bh)=\sum_{n\in\Z}\prod_{i=1}^k f(n+h_i),\quad
   I=[X/L^{k+3},X],\quad f_X=\Lambda\ind_I ,
\]
where $\Lambda$ is the von Mangoldt function. Uniformly on
$\mathcal A(B)$, deleting small primes and proper prime powers costs
$O_k(X/L^{k+3}+\sqrt X L)$ possible anchors for each shift tuple.
On the remaining primes $\log p=L+O_k(\log L)$. Thus
\begin{equation}\label{wt}
 \frac{A_{f_X}(\bh)}X
   =\big(1+O_k(\log L/L)\big)\frac{L^k P(\bh)}X+o(1)
   \ll_k \Ss(\bh)+o(1),
\end{equation}
where the additive errors are uniform. The contribution from row
type $t$ to \eqref{corr} is exactly $(Y/L)^k[L^kP/X]_t$.
For $\alpha\in\DD$ the contribution of all $t<k$ is therefore
$o(1)$ by \eqref{moment} at $a=1$.

We are left with one assertion for a given order $k$,
\begin{equation}\label{transfer}
       [A_{f_X}/X]_k\ \longrightarrow\ |B|\quad
       \text{along the grid \eqref{grid} for all fixed boxes } B .
\end{equation}
If it holds for $\alpha\in\DD$, then $\alpha\in\Pp_k$. Indeed
\eqref{wt} gives the full count along the grid. Between adjacent grid
sizes the unnormalized count is bounded above by the next count on
a slightly enlarged box and below by the preceding count on a
slightly shrunken box. More precisely one first fixes an inner and an
outer box with boundaries at positive distance from the boundary of
$B$, then uses $\pi(X_{j+1})/\pi(X_j)\to1$ to absorb the rescaling of
each coordinate. Divide by $N$ and let the two volumes tend to $|B|$.
Degenerate boxes need only the upper bound.

Conversely, if \eqref{transfer} holds at order $k$ and
$\alpha\in\OO\setminus\DD$, then $\alpha\notin\Pp_k$. For the box
$[-s,s]^{k-1}$ in Lemma~\ref{pigeon}, tuples on distinct rows give
$(2s)^{k-1}+o(1)$, and the row through the origin contributes at
least one more along a subsequence. These contributions are disjoint
since their row counts are $k$ and $1$. Thus only the distinct-row
estimate \eqref{transfer} is needed for either direction.

\section{From a uniformity estimate to every fixed order}\label{sec:uniform}

We need to count pairs $(q,r)$ for which replacing the primes by a
simpler model makes a large error. We then show that these pairs
account for very few angles. An average of prime counts over the basis variables suffices in
\cite[Section 3.1]{GaoB}. Here we need to bound the error separately
for almost every basis, with a precise bound on the number of
exceptions. The next lemma explains how much one exception costs.

\begin{lemma}\label{cover}
For each fixed $(q,r)$ satisfying \eqref{bas}, all multipliers giving
that basis can be covered by at most four intervals of length
$O(L^4/X^2)$.
\end{lemma}
\begin{proof}
For each sign in $qc-rb=\pm1$, the residue of $b$ modulo $q$ is
fixed. Also $0\le b\le q$ and
$|\alpha-b/q|\le1/(Nq)$ for large $X$. Now use $q\ge X/L^3$.
\end{proof}

\subsection{Replacing the primes for most bases}

We state the analytic input precisely because a bound with a fixed
power of a logarithm saved would be inadequate here. Set
$w=\exp(L^{1/10})$ and
\[
 C(n)=\left(\prod_{p<w}\frac{\ind_{p\nmid n}}{1-1/p}\right)
             \big(1-\chi(n)n^{\beta-1}\big),\qquad 1\le n\le X ,
\]
where the model depends on $X$ through $w$. We use the exceptional
zero convention of \cite[Section 5]{Leng}, cf.\
\cite[Definition 2.1]{TT}. With a sufficiently small fixed
$c_0>0$, consider a real zero $1-c_0/\log w<\beta<1$ of a
primitive real character $\chi$ of conductor $D\le w$. There is
at most one such character and zero. In their absence we replace
the last parenthesis by $1$.
Along any unbounded sequence on which it occurs, $D\to\infty$,
since $\beta\to1$ and no fixed nonprincipal Dirichlet $L$-function
vanishes at $1$.

Leng's Theorem~7 \cite[p.~32]{Leng} states, for each fixed $d\ge2$, that
\begin{equation}\label{leng}
        \|\Lambda-C\|_{U^d[X]}\ll_d \exp(-L^{c_d})
                  \qquad(c_d>0).
\end{equation}
The following description fixes the normalization in \eqref{leng}.
For a function $F$ on a finite cyclic group, put
$\partial_t F(x)=F(x)\overline{F(x+t)}$. With each variable
averaged uniformly and independently, the Gowers norm is given by
\[
  \|F\|_{U^d}^{2^d}
     =\E_{x,t_1,\ldots,t_d}\partial_{t_d}\cdots\partial_{t_1}F(x).
\]
Thus $d=2$ uses the four corners $x,x+t_1,x+t_2,x+t_1+t_2$.
For a function on $[1,X]$, extend it by zero to a cyclic group of
order $P>2^{d+1}X$ and divide its group norm by
$\|\ind_{[1,X]}\|_{U^d}$ to get its interval norm.
The ratio is independent of $P$. In a contributing cube, lift
the base vertex and its $d$ neighbours to $[1,X]$. Their differences
give integer steps of size less than $X$. All vertices formed with
these steps lie between $-dX$ and $(d+1)X$. A vertex congruent to
a point of $[1,X]$ must equal that point, since $(d+2)X<P$.
Thus we count the same integer cubes for every such $P$, and the
factors $P^{-d-1}$ cancel. Since $\|\ind_{[1,X]}\|_{U^d}\le1$,
the group norm of the zero extension is at most the interval norm.

\begin{lemma}\label{most}
Let $C_X=C\ind_I$, extended by zero. For some $c=c(k)>0$, all
but $O_k(X^2\exp(-L^c))$ pairs $1\le q,r\le X$ satisfy
\begin{equation}\label{mosteq}
         |A_{f_X}(\bh)-A_{C_X}(\bh)|\le X/L^2
\end{equation}
simultaneously for $h_i=u_iq+v_ir$ with distinct labels
$z_i=(u_i,v_i)$, $z_1=0$ and $|u_i|,|v_i|\le L^2$.
\end{lemma}

\begin{proof}
\emph{1. Keep track of the sign of each error.}
Fix the labels for now. Write $y=(q,r)$, let
$\ell_i(n,y)=n+z_i\cdot y$, and put
\[
   D_{\mathbf z}(y)=A_{f_X}(\bh)-A_{C_X}(\bh),\qquad h_i=z_i\cdot y .
\]
Large positive and negative values of $D_{\mathbf z}$ could cancel in a sum
over $y$. We need to count both. Set $W(y)=\operatorname{sgn}D_{\mathbf z}(y)$
on $[1,X]^2$ and $W(y)=0$ elsewhere. Then
\[
 \sum_{1\le q,r\le X}|D_{\mathbf z}(y)|=\sum_y W(y)D_{\mathbf z}(y).
\]
The key point is that $W$ depends only on $q,r$, even though it was
chosen using the count. We can absorb
\emph{any} such weight with $|W|\le1$ in one Cauchy--Schwarz step.

Replace the $k$ factors in the product one at a time. The difference
is a sum of $k$ terms. In the term where the $j$th factor changes,
the weighted sum is
\begin{equation*}
 \sum_{n,y} W(y)\,(E\ind_I)(\ell_j(n,y))
                \prod_{i\ne j}G_i(\ell_i(n,y)),
 \qquad E=(\Lambda-C)\ind_{[1,X]} .
\end{equation*}
Here $G_i=f_X$ for $i<j$ and $G_i=C_X$ for $i>j$.
All these functions have absolute value $O(L)$ by Mertens' theorem.
Only the labels need to be distinct. If two shifts happen to agree
for a particular $y$, the same expansion applies.

\emph{2. Put the sum on a finite group.}
Take a prime $P\asymp_k XL^2$ with $P>10\cdot 2^k XL^2$.
Use zero extensions on $\mathbb F_P$ and write $x=(n,y)$.
The resulting sum over $\mathbb F_P^3$ is exact. The weight forces
$q,r\in[1,X]$. Since $\ell_1=n$, the factor at $\ell_1$ forces
$n\in[1,X]$ even when $j=1$. Hence $|\ell_i|\le X+2XL^2$ over the
integers. Reduction modulo $P$ cannot bring an argument outside
$[1,X]$ back into that interval.

To apply \eqref{leng} to $E$ we remove the cutoff at the $j$th
factor only. Write $\ind_I(t)=\sum_{\xi\bmod P}b_\xi e(\xi t/P)$.
The geometric sum formula gives
$|b_\xi|\ll (1+|\xi|)^{-1}$ for $|\xi|\le P/2$.
Thus $\sum_\xi|b_\xi|\ll\log P$. Each new factor
$E_\xi(t)=E(t)e(\xi t/P)$ has
\[
        \|E_\xi\|_{U^k(\mathbb F_P)}
          =\|E\|_{U^k(\mathbb F_P)}\le\|\Lambda-C\|_{U^k[X]},
\]
because the second difference of a linear phase is identically one.

\emph{3. Remove the other factors.}
We claim that
\[
 \left|\E_x E_\xi(\ell_j(x)) W(y)\prod_{i\ne j}G_i(\ell_i(x))\right|
    \le \|E_\xi\|_{U^k(\mathbb F_P)}\prod_{i\ne j}\|G_i\|_\infty .
\]
Divide the $G_i$ by their suprema, the zero case being immediate.
To remove a factor, shift $x$ in a direction that leaves that factor
unchanged and increases $\ell_j$ by one. Here are all the directions.

\begin{itemize}
\item[$\bullet$] For $W$ use $(1,0,0)$. Moving $n$ changes neither $q$ nor $r$.
\item[$\bullet$] For $G_i$ choose $b\in\mathbb F_P^2$ with
$(z_j-z_i)\cdot b=1$. If $u_j\ne u_i$, take
$b=((u_j-u_i)^{-1},0)$. Otherwise take
$b=(0,(v_j-v_i)^{-1})$. The inverse exists since the labels
are distinct and $2L^2<P$. In direction $d_i=(-z_i\cdot b,b)$
we have $\ell_i(d_i)=0$ and $\ell_j(d_i)=1$.
\end{itemize}

For example, take $k=2$ and the forms $n$ and $n+q+2r$.
To keep $E_\xi(n+q+2r)$, first move $n$ to remove $W$, then move $q$
to remove the factor at $n$. To keep $E_\xi(n)$ instead, the second
direction is $(1,-1,0)$, which keeps $n+q+2r$ fixed.

Here is the calculation behind each removal. If $|H|\le1$ and
$H(x+td)=H(x)$ for every $t$, then
\[
 \begin{aligned}
 |\E_x H(x)B(x)|^2
   &=|\E_x H(x)\E_t B(x+td)|^2\\
   &\le \E_x|\E_t B(x+td)|^2
    =\E_{x,t}B(x)\overline{B(x+td)}.
 \end{aligned}
\]
The last equality follows by expanding the square and taking the
difference of the two shifts. With $H=W$ the first step gives
\[
   \E_{x,t_1}\partial_{t_1}E_\xi(\ell_j(x))
         \prod_{i\ne j}\partial_{t_1}G_i(\ell_i(x))
\]
as an upper bound for the squared normalized average. Every copy
of $G_i$ is still unchanged in direction $d_i$. At later steps
the same calculation applies with $(x,t_1,\ldots,t_a)$ as the
averaging variable and $(d_i,0,\ldots,0)$ as the direction. All
copies of $G_i$ form one bounded factor. Shifting $x$ takes one
more difference of $E_\xi$ since $\ell_j(d_i)=1$.
After $k$ steps the $2^k$-th power
of the absolute average is bounded by
$\E_{x,t_1,\ldots,t_k}\partial_{t_k}\cdots\partial_{t_1}E_\xi(\ell_j(x))$.
Since $n$ has coefficient one, $\ell_j(x)$ is uniform. This gives $\|E_\xi\|_{U^k}^{2^k}$.

\emph{4. Count exceptional pairs.}
Returning to sums costs $P^3$. The Fourier coefficients cost
$O(\log P)$, and the other $k-1$ factors cost $O_k(L^{k-1})$.
Summing the $k$ terms and applying \eqref{leng} gives
\[
 \sum_{1\le q,r\le X}|D_{\mathbf z}(y)|
    \ll_k P^3(\log P)L^{k-1}\exp(-L^{c_k})
    \ll_k X^3 L^{k+6}\exp(-L^{c_k}).
\]
Each failure of \eqref{mosteq} costs more than $X/L^2$ in this
sum. There are $O_k(L^{4(k-1)})$ lists of labels, since $z_1=0$.
Taking the union over these lists gives
$O_k(X^2 L^{5k+4}\exp(-L^{c_k}))$ exceptional pairs in total. Taking $c=c_k/2$ absorbs the logarithmic power.
\end{proof}

\subsection{What remains of a possible exceptional zero?}

For Dirichlet characters $\chi_i$ of conductors $d_i$, each primitive
and possibly trivial of conductor one, define
\begin{equation}\label{Udef}
 U(\bh;\chi_1,\ldots,\chi_k)=
  \E\left[\prod_i\chi_i(a+h_i)\ \middle|\
                  (\,\prod_i(a+h_i),D_*\,)=1\right],
       \qquad D_*=\lcm_i d_i ,
\end{equation}
with $a$ uniform modulo $D_*$. Set $U=0$ when the condition is
impossible, in which case $\Ss=0$. We have $|U|\le1$ and $U$
factors over prime powers by the Chinese remainder theorem.

\begin{lemma}\label{model}
For every $\alpha\in\OO$ and fixed $k,B$,
\[
                      [A_{C_X}/X]_k\longrightarrow |B|.
\]
\end{lemma}
\begin{proof}
Let $I_{\bh}=\bigcap_i(I-h_i)$. In the expansion of the correction
factors in $C$, a subset $J\subset\{1,\ldots,k\}$ selects $\chi$
at the indices in $J$ and the trivial character elsewhere. Write
$U_J$ for \eqref{Udef} with these choices, and put
\[
 W_J(\bh)=\frac1X\int_{I_{\bh}}\prod_{i\in J}(t+h_i)^{\beta-1}\,dt .
\]
Each $W_J$ lies between zero and one. When the zero is absent we
use only $J=\varnothing$. Uniformly for distinct shifts with $|h_i|\le X$ we claim
\begin{equation}\label{siegeval}
 \frac{A_{C_X}(\bh)}X
   =\Ss(\bh)\sum_J(-1)^{|J|}U_J(\bh)W_J(\bh)+o(1).
\end{equation}

To see this, first fix the residue of the anchor modulo $D$,
taking $D=1$ if there is no character. All prime factors of $D$
may be included in the sieve. If the endpoint $p=w$ has to be
added, the change after normalization is
$O_k(L^{O_k(1)}(1/w+1/X))$. For the remaining primes below $w$
use inclusion and exclusion through two consecutive orders
$m,m+1$ with $m=\lfloor L^{1/3}\rfloor$.
For a squarefree product $a$ of these primes the forbidden choices
occupy $\prod_{p\mid a}\nu_p$ residue classes modulo $a$. For each
combined residue modulo $aD$ the weighted count differs from the
integral divided by $aD$ by $O(1)$, since the weight on $I_{\bh}$
is monotone and at most one. The total rounding cost before division
by $X$ is bounded by
\[
         L^{O_k(1)}D(1+kw)^{m+2}=X^{o(1)}.
\]
The two alternating bounds differ in density by at most
$(C_k\log L)^{m+1}/(m+1)!$, before the sieve normalization
$O_k((\log w)^k)$. Apply these bounds to the positive weight in
each residue modulo $D$ before multiplying by the character signs.
The same calculation applies to the product of local densities.

Combining the residues at $D$ gives precisely the conditional mean
$U_J$ times the local sieve factors there, even for $J=\varnothing$.
Extending the local product to all primes costs $o(1)$ uniformly,
since $\log\Delta=O_k(L)$, the omitted relative error is $O_k(L/w)$
and $\Ss_z\ll_k(\log L)^{O_k(1)}$ for distinct shifts of size at most
$X$. The last bound follows by bounding factors at primes dividing
$\Delta$ by $F(\Delta)^k$ in product and using the convergent tail
elsewhere. This proves \eqref{siegeval}.

The empty subset contributes $\Ss V$ up to the deletion of an
interval of normalized length $O_k(L^{-k-3})$. For $J\ne\varnothing$,
let $p$ be the largest odd prime dividing $D$. A primitive real
nonprincipal character has squarefree odd conductor part and
$2$-part at most $8$, so $p\to\infty$. If $p\nmid\Delta$, the local
numerator is a quadratic character sum of a product of distinct
linear factors, omitting at most $k$ residues. The Weil bound
\cite[Theorem 11.23]{IK}, divided by at least $p-k$ allowed
residues, gives $|U_J|\ll_k p^{-1/2}$. On $p\mid\Delta$ we use
$|U_J|\le1$. By \eqref{congr} and \eqref{moment},
\[
       [\Ss |U_J|]_k\ll_{k,B} p^{-1/2}+(1/p+1/R)^{1/2}=o(1).
\]
This argument requires no rate of growth for the conductor.
Equation \eqref{meanS} now proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{test}]
For each $k$ and each grid point take all intervals from
Lemma~\ref{cover} corresponding to the exceptional pairs in
Lemma~\ref{most}. At $X=X_j$ the sum of their $g$-costs is at most
\[
   O_k\!\left(L^4\exp\{-L^{c(k)}
                       +(\log(2L))^6\}\right).
\]
The series over $j$ converges since $L\sim\sqrt j$. Let $\Ex$ be
the union over $k$ of the corresponding limsup sets. The tail covers
give $\mathcal H^g(\Ex)=0$. For $\alpha\in\OO\setminus\Ex$, each
fixed box eventually has labels within the common bounds of
Lemma~\ref{most}, by \eqref{sizes}. Thus \eqref{mosteq} and
Lemma~\ref{model} give \eqref{transfer} for every fixed order and
box. The deductions following \eqref{wt}, together with
Lemma~\ref{weak}, complete the proof.
\end{proof}

\section{Full dimension and the distribution of gaps}\label{sec:dim}

\begin{proof}[Proof of Theorem~\ref{full}]
We first construct enough multipliers passing \eqref{CF}. At depth
$j\ge0$ allow the next digit to be at most
\[
                  A_j=\max\{1,\lfloor j/\log^4(j+2)\rfloor\}.
\]
On the resulting continued fraction set $K$ we have
$j\ll\log q_j\ll j\log(j+2)$ for large $j$, by the Fibonacci lower
bound and $q_{j+1}\le(a_{j+1}+1)q_j$. Thus $F(q_j)\ll\log(j+2)$
and $K\subset\DD$.

Give each allowed child of a continued fraction cylinder a share
of its parent's mass proportional to the child's interval length.
If $\theta=q_{j-1}/q_j\in[0,1]$, the fraction of length in the
child with digit $a$ is
\[
              \frac{1+\theta}{(a+\theta)(a+1+\theta)}.
\]
This follows from the cylinder length $1/(q_j(q_j+q_{j-1}))$,
with $q_{-1}=0,q_0=1$. The discarded fraction is at most
$2/(A_j+1)$, and the first child alone always retains at least
one third of the length. The probability measure $\mu$ just
defined therefore satisfies, on any allowed cylinder $J$ of depth $n$,
\[
  \mu(J)\le |J|\exp\!\left(O\left(\sum_{j<n}1/A_j\right)\right)
          \le |J|\exp\!\left(O((\log(n+2))^5)\right).
\]

For an interval $I_0$ of length $r$ stop each path the first time
$q_j\ge r^{-1/2}$. Each stopping cylinder has length at most $r$
and depth $O(\log(1/r))$. Those meeting $I_0$ have disjoint interiors
and total length at most $3r$. Hence
\[
  \mu(I_0)\le 3r\exp\big(O((\log\log(1/r))^5)\big)=o(g(r)).
\]
This gives $\mu(\Ex)=0$. Also $\mu(I_0)\ll_\eps r^{1-\eps}$ for
every $\eps>0$, so any set of full $\mu$-measure has dimension one
by the mass distribution principle. Apply Theorem~\ref{test} on
$K\setminus\Ex$.

We next justify the probabilistic conclusions. Place the $N$ points
on a circle of circumference $N$. Let $U$ be a uniform point and
$Z_i$ the number of marks in $U+B_i$ for fixed disjoint bounded
intervals $B_i$. A mixed factorial moment of total order $k$ counts
ordered distinct marks with the prescribed memberships. List the
intervals with repetitions as $J_1,\ldots,J_k$. Integrating over
$U$ gives the correlation measure in \eqref{corr} tested against
\[
     (y_2,\ldots,y_k)\longmapsto
             \int_\R\ind_{J_1}(t)\prod_{i=2}^k\ind_{J_i}(t+y_i)\,dt .
\]
For large $N$ the relevant differences have unique bounded lifts.
The test function is continuous with compact support. Its limiting
integral is $\prod_i |J_i|$ by Fubini, also the exact answer for
$k=1$. The mixed factorial moments thus converge to those of
independent Poisson variables. These determine the joint law
since the Poisson moment generating functions are finite near zero.

Finally choose a uniform mark as origin. The $j$th factorial moment
of the number of \emph{other} marks in $(0,s]$ is
$R_{j+1}(N,(0,s]^j;\alpha)\to s^j$. The chance that this count is
zero tends to $e^{-s}$, by the same moment argument or the alternating
bounds from inclusion and exclusion. This chance is exactly the
fraction of clockwise gaps strictly longer than $s$, since the
right endpoint $s$ is included in the counting window.
\end{proof}

For comparison, restricting all digits to a fixed $A\ge4$ in the same
construction gives $\mu(I_0)\ll r^{1-C/A}$ for an absolute $C$, by
the same stopping argument. These sets lie in $\BA$, and hence
$\dH\BA=1$. Conversely at every step a fixed bound $A$ discards at
least $1/(A+2)$ of the length. Every depth-$n$ interval has length
at least $1/(2(A+1)^{2n})$, so the sum of $g$-costs is bounded by
$(1-1/(A+2))^n\exp(O_A((\log(n+2))^6))$. Taking the countable
union over $A$ shows $\mathcal H^g(\BA)=0$. This explains the need
for a different estimate at low orders.

\subsection{Why a smaller power misses some clusters}

\begin{proposition}\label{sharp}
There is a single set of Hausdorff dimension one on which
\begin{align*}
    \frac{q\log q\,\dist{q\alpha}}{F(q)^\tau}&\longrightarrow\infty
        && \text{for every fixed }0\le\tau<2,\\
    \limsup_{N\to\infty} R_k(N,[-s,s]^{k-1};\alpha)&=\infty
        && \text{for every }s>0\text{ and }k\ge2.
\end{align*}
\end{proposition}
\begin{proof}
Modify the digit construction of Theorem~\ref{full} at sparse
depths $j=j_m=\lceil\exp(m^2)\rceil$, for sufficiently large
integers $m$. Write $M_m=\prod_{p\le m}p\le\sqrt{j_m}$. At depth
$j$ choose the next two digits $a,b$ in $[1,M_m]$ so that
\[
  (a q_j+q_{j-1},M_m)=1,\qquad Q=b(aq_j+q_{j-1})+q_j\equiv0\pmod{M_m}.
\]
At each prime the first condition excludes at most one residue
for $a$, since consecutive denominators are coprime. The second
then determines $b$ modulo $M_m$. Use the least positive choices
and force the next digit to be
\[
                 \left\lfloor\frac{\log Q\,\log(2F(Q))}{F(Q)^2}
                       \right\rfloor .
\]
Here $Q=q_{j+2}$ and $F(Q)\ge F(M_m)\to\infty$. The digit tends
to infinity by $F(Q)\ll\log\log(10Q)$. At every level $i$, the next
digit is at most $O(i+1+\log q_i)$. The recurrence for denominators
then gives $\log q_i=O(i\log(i+2))$ by induction.

At $Q$ the continued fraction inequalities give
\[
           Q\log Q\,\dist{Q\alpha}\sim F(Q)^2/\log(2F(Q)).
\]
All other convergents satisfy \eqref{CF}, since the two digits
used to arrange divisibility are at most $\sqrt{j_m}$. The reduction
in Lemma~\ref{weak} works with $F^\tau$ for $0\le\tau\le2$ because
$F(m)^\tau\le m^2$. This proves all the weaker tests. Repeat the
count of Lemma~\ref{pigeon} with $q=Q$ and any fixed $H=\sqrt{s/2}$.
Now $N/\varphi(Q)\sim H\sqrt{\log(2F(Q))}\to\infty$, so
\eqref{pigeoncount} divided by $N$ tends to infinity at each fixed
order.

At a forced step the chosen child has length at least a constant
times $(1+a_{i+1})^{-2}$ times its parent's length. Assigning it
all of the mass therefore costs $O(\log(i+2))$ in the logarithm of
the mass-to-length ratio. Through depth $n$ this adds only
$O((\log(n+2))^{3/2})$ in total. The stopping argument of
Theorem~\ref{full} remains valid and gives dimension one.
\end{proof}

\section{Power savings for pairs and triples}\label{sec:fourier}

In this section $k=2$ or $3$. For a finitely supported function on
$\Z$ let $\widehat f(\theta)=\sum_n f(n)e(-n\theta)$ on
$\T=\R/\Z$. We first separate the geometry of the exceptional set
from the choice of an approximation to the primes.

\begin{proposition}\label{parseval}
Suppose $G_X$ is supported in $I$, with
\begin{equation}\label{hypnorms}
   \|G_X\|_\infty\le X^{o(1)},\qquad
   \|\widehat{f_X}-\widehat{G_X}\|_\infty\le X^{1-\eta+o(1)}
\end{equation}
for some $0<\eta\le1/4$. Suppose also that for every $\alpha\in\OO$
and fixed box,
\begin{equation}\label{hyplocal}
        [\,|A_{G_X}/X-\Ss V|\,]_k=o(1).
\end{equation}
Then \eqref{transfer} holds for all $\alpha\in\OO$ outside a set of
dimension at most $1-2\eta$ for pairs and $1-\eta$ for triples.
\end{proposition}

\begin{proof}
For arbitrary shifts, including repeats, the Fourier transform of
$A_f$ in its $k-1$ free variables is
$\prod_{i=1}^k\widehat f(\theta_i)$ with
$\theta_1=-\sum_{i=2}^k\theta_i$. Telescope the difference of the
two products, take the supremum in the differing factor and integrate
the squares of the others. Any $k-1$ frequencies are independent
Haar variables. Parseval gives
\[
 \sum_{h_2,\ldots,h_k\in\Z}|A_{f_X}(\bh)-A_{G_X}(\bh)|^2
 \ll_k X^{2-2\eta+o(1)}(X^{1+o(1)})^{k-1}.
\]
Call a tuple exceptional if the absolute difference exceeds $X/L^2$.
There are at most $X^{k-1-2\eta+o(1)}$ exceptional tuples.

For pairs, discard a basis if it represents \emph{two} exceptional
differences with linearly independent labels in $[-L^2,L^2]^2$.
Two fixed labels and two differences determine $q,r$ by an invertible
linear system. Hence at most $X^{2-4\eta+o(1)}$ bases are discarded.
For every remaining basis the exceptional labels lie on one line
through the origin. There are $O_B(T)$ such labels in the coordinate
box, since $R\ll T$.

For triples discard a basis if even one exceptional tuple has
independent labels $z_2,z_3$ in the same label range.
This gives at most $X^{2-2\eta+o(1)}$ discarded bases. In a remaining
basis there are $O_B(YT)$ possible exceptional tuples of distinct
shifts. Indeed, after fixing the nonzero label $z_2$, the label
$z_3$ must lie on its line.

In either case the exceptional tuples occupy $O_B(1/R)=o(1)$ of
the normalized count. Their contribution on distinct rows tends
to zero by \eqref{moment}, \eqref{wt}, \eqref{hyplocal} and
Cauchy--Schwarz. The other tuples cost $O_{k,B}(L^{-2})$ in replacing
$A_{f_X}/X$ by $A_{G_X}/X$. This proves \eqref{transfer} on the
remaining bases using \eqref{meanS}. The limsup of the discarded
intervals in Lemma~\ref{cover} has the claimed dimension, since for
any larger exponent the sum of the diameter powers over \eqref{grid}
is finite.
\end{proof}

\subsection{The approximation and its arithmetic factors}

We give enough detail to check that the approximation counts the
correct patterns. Write
\[
 c_m(n)=\sum_{a\bmod m}^{*}e(an/m)
       =\sum_{a\mid(m,n)}a\mu(m/a)
\]
for the Ramanujan sum, where the first sum uses reduced residues.
For a primitive character $\chi$ of conductor $d$, including the
character $\mathbf 1$ of conductor one, put
\begin{equation}\label{Fchi}
   H_{\chi,Q}(n)=F(d)\chi(n)
       \sum_{\substack{m\le Q\\(m,d)=1}}\frac{\mu(m)c_m(n)}{\varphi(m)} .
\end{equation}
We will use two choices of $Q$. For the first take $Q=X^{1/9}$.
Let $\mathcal Z$ consist of all zeros $\rho=1-\sigma+i\gamma$ of
primitive Dirichlet $L$-functions with
\[
         0<\sigma\le1/9,\qquad |\gamma|\le Q,\qquad d\le Q ,
\]
counted with multiplicity and labeled by the character $\chi_\rho$.
Adjoin a symbol $\rho=1$ with $\sigma=\gamma=0$,
$\chi_1=\mathbf 1$. Give it sign $+1$ and give the zeros sign $-1$.
Green's approximation \cite[Proposition 4.6, Lemmas 5.2 and 6.2]{Green}
gives \eqref{hypnorms} with $\eta=1/54$ for
\begin{equation}\label{greenmodel}
 G_X(n)=\ind_I(n)\sum_{\rho\in\mathcal Z\cup\{1\}}
             \epsilon_\rho n^{\rho-1}H_{\chi_\rho,Q}(n),\qquad
           \sum_{\rho\in\mathcal Z\cup\{1\}} X^{-\sigma}\ll1 .
\end{equation}
In fact the Fourier error on $[1,X]$ is at most $X^{1+o(1)}Q^{-1/6}$.
Restriction to $I$ costs $O(L)$ by convolution with the Fourier
transform of an interval. For $n\in I$, the divisor identity for
$c_m(n)$ bounds \eqref{Fchi} by $X^{o(1)}$, since summing first
over $a\mid n$ costs at most the divisor function times $X^{o(1)}$.
The zero sum then gives the pointwise bound. In \cite[Definition 4.3 and (6.6)]{Green} the full denominator
is $dm$, and the cutoff is on $m\le Q$, the part coprime to $d$.
The exponent in the first line of Theorem~\ref{small} comes from
$Q^{-1/6}=X^{-1/54}$.

Our second choice will be the single term
$G_X=\ind_I H_{\mathbf 1,Q}$ with $Q=X^{1/4}$. We verify the local
calculation for both choices at once.

\begin{lemma}\label{physical}
For either choice, write
\[
  J_\rho(\bh)=\frac1X\int_{I_{\bh}}\prod_{i=1}^k(t+h_i)^{\rho_i-1}\,dt
\]
for a list $\rho=(\rho_1,\ldots,\rho_k)$ of terms in the model.
Uniformly for distinct shifts $|h_i|\le X$,
\begin{equation}\label{physeq}
 \frac{A_{G_X}(\bh)}{X}
 =\Ss(\bh)\sum_{\rho}\Big(\prod_i\epsilon_{\rho_i}\Big)
     U(\bh;\chi_{\rho_1},\ldots,\chi_{\rho_k})J_\rho(\bh)+o(1).
\end{equation}
\end{lemma}

\begin{proof}
Fix the list of characters and put $D_*=\lcm_i d_i$,
$\Sigma=\sum_i\sigma_i$. Expand the Ramanujan sums by their divisors.
In each factor the sum of absolute coefficients, apart from
$F(d_i)$, is at most
\[
                \sum_{m\le Q}\frac{\sum_{a\mid m}a}{\varphi(m)}
                \le Q^{1+o(1)} .
\]
The divisibility requirements on $n+h_i$ specify one progression
or none. Further fixing $n$ modulo $D_*$ still leaves at most one
progression. Replace the weighted count on each progression by its
density times the integral. The error is bounded by the supremum
and total variation of the weight, which together are
$\ll_k Q X^{-\Sigma}L^{O_k(1)}$ by differentiation on $I_{\bh}$.
In the single-term case this bound is $O(1)$. Thus before division
by $X$, the errors summed over all lists are at most
\[
 \begin{cases}
   Q^{2k+1}X^{o(1)}&\text{for \eqref{greenmodel}, since }D_*\le Q^k,\\
   Q^k X^{o(1)}&\text{for the single term}.
 \end{cases}
\]
Both are $o(X)$ for $k\le3$. Here we used \eqref{greenmodel} to
sum $X^{-\Sigma}$.

We now extend the sums over $m_i$ in the resulting densities to
infinity. For a fixed list of $m_i$ the density is the complete
residue average of the product of characters and Ramanujan factors.
It factors over primes. Keep $\prod_i F(d_i)$ outside for the
moment. At $p$ choose the subset of indices for which $p\mid m_i$.
Each chosen index contributes
\[
             -c_p(n+h_i)/(p-1)
               =\begin{cases}-1&p\mid n+h_i,\\
                              1/(p-1)&p\nmid n+h_i .
                 \end{cases}
\]
For $p\nmid D_*\Delta$, the singleton averages vanish and any
larger subset has average $O_k(p^{-2})$ in absolute value. At most
one chosen factor can have argument divisible by $p$. For
$p\mid D_*\Delta$, the bound for a nonempty subset is $O_k(p^{-1})$
by averaging the absolute value of just one chosen factor.
The empty subset always has average of absolute value at most one.

For a term omitted by the cutoff,
$\lcm(m_1,\ldots,m_k)>Q$. Weighting the absolute local averages
by the square root of this least common multiple bounds the tail by
\[
   \frac{\prod_i F(d_i)}{\sqrt Q}
   \prod_{p\nmid D_*\Delta}(1+O_k(p^{-3/2}))
   \prod_{p\mid D_*\Delta}(1+O_k(p^{-1/2}))
   \ll_k Q^{-1/2} X^{o(1)} .
\]
Indeed $D_*\Delta\le X^{O_k(1)}$ and the divisor bound suffices
for the last product. Multiplication by
$|J_\rho|\le X^{-\Sigma}L^{O_k(1)}$ and summation preserve $o(1)$.

In the unrestricted product, summing the two choices at $p\nmid d_i$
gives $\ind_{p\nmid n+h_i}/(1-1/p)$. At $p\mid d_i$ the character
already vanishes on nonunits and $F(d_i)$ supplies the denominator.
Thus the complete average is exactly $\Ss$ times \eqref{Udef},
including when the shifts exhaust a residue field. This proves
\eqref{physeq}.
\end{proof}

\subsection{Removing the terms from zeros}\label{sec:zero}

The pole alone already gives \eqref{hyplocal}, by
Lemma~\ref{physical} and $|I_{\bh}|/X=V+O_k(L^{-k-3})$.
To handle \eqref{greenmodel} we show how a large conductor or
a large height forces cancellation.

\begin{lemma}\label{conduct}
For any sequence of character lists with $D_*\to\infty$,
\[
                    [\Ss |U|]_k\longrightarrow0 .
\]
\end{lemma}
\begin{proof}
Take the largest exact prime power $p^a$ dividing $D_*$. It tends
to infinity, since bounding every prime power bounds their least
common multiple. All other local means have absolute value at most one.
If $a=1$, we can assume $p>2k$. On $p\nmid\Delta$, write the local
characters as powers of one generator of the character group.
The resulting polynomial has at most $k$ distinct roots and at
least one root of multiplicity not divisible by $p-1$. The
multiplicative character bound \cite[Theorem 11.23]{IK} gives
$O_k(p^{-1/2})$ after normalization, removing at most $k$ extra
residues for the unit condition. Equation \eqref{congr} handles
$p\mid\Delta$ by Cauchy--Schwarz.

Suppose $a\ge2$. Put $b=\lfloor a/2\rfloor$ and $s=a-b$. For the
local characters $\psi_i$ modulo $p^a$ we can write
\[
       \psi_i(1+p^s u)=e(B_i u/p^b)
\]
with at least one $B_i$ a unit modulo $p$. Indeed $2s\ge a$ gives
$(1+p^s u)(1+p^s v)\equiv1+p^s(u+v)\pmod {p^a}$, also for $p=2$.
A character of exact conductor $p^a$ is nontrivial on the kernel of
reduction to $p^{a-1}$, giving the unit assertion.

Translate the anchor $x$ by $p^s u$ and average over $u\bmod p^b$.
The unit restrictions are unchanged. By orthogonality the average
vanishes unless
\[
   \sum_i\frac{B_i}{x+h_i}\equiv0\pmod {p^b},\qquad
   P(x)=\sum_i B_i\prod_{j\ne i}(x+h_j)\equiv0\pmod {p^b}.
\]
The two congruences are equivalent on the allowed residues.
Let $v$ be the minimum $p$-adic valuation of the coefficients of
$P$. Evaluating at $-h_i$ for a unit $B_i$ gives $v\le v_p(\Delta)$.
The tuples with $v_p(\Delta)\ge a/4$ have negligible weighted
count by \eqref{congr} and \eqref{moment}, since some difference
is divisible by $p^{\lceil a/(4\binom{k}{2})\rceil}\to\infty$.

On the other tuples the polynomial $p^{-v}P$ has a unit coefficient
and must vanish modulo $p^t$ with
$t=b-v\ge\lfloor a/2\rfloor-\lceil a/4\rceil+1\ge a/6$.
The last inequality follows from $(a-1)/4\ge a/6$ for $a\ge3$,
and $t=1$ when $a=2$.
A polynomial of degree at most $d=k-1$ with a unit coefficient
can have such roots in at most $d$ residue classes modulo
$p^\ell$, $\ell=\lceil t/d\rceil$. Indeed, interpolate at $d+1$
integer roots distinct modulo $p^\ell$ if they exist. Each denominator
in the Lagrange interpolation formula has valuation at most
$d(\ell-1)<t$. Each numerator has all coefficients divisible by
$p^t$, since it contains the polynomial value at the chosen integer.
The formula would force every coefficient to be divisible by $p$.
The proportion of allowed anchors is at least $1/(k+1)$ whenever
nonzero, since it is $1-\nu_p/p$. Thus the absolute local mean is
$O_k(p^{-\ell})=o(1)$ as required.
\end{proof}

\begin{lemma}\label{osc}
For any lists with $\max_i|\gamma_i|\to\infty$ in
\eqref{greenmodel}, $[\,\Ss X^\Sigma |J_\rho|\,]_k\to0$.
\end{lemma}

\begin{proof}
Write $y_i=h_i/X$. Up to a constant of modulus one,
$X^\Sigma J_\rho$ is the integral over $L^{-k-3}\le x+y_i\le1$
for all $i$ of
\[
          \prod_i(x+y_i)^{-\sigma_i}
                \exp\!\left(i\sum_i\gamma_i\log(x+y_i)\right).
\]
The amplitude has uniformly bounded $L^2$ norm by H\"older since
$2k/9<1$. The contribution of $\min_i(x+y_i)<\delta$ is
$O_k(\sqrt\delta)$. Also we can discard shifts with
$|y_i-y_j|<\delta$ at cost $O_{k,B}(\sqrt\delta)+o(1)$ in the
weighted mean, by \eqref{near} and \eqref{moment}.

On the remaining region the integral tends to zero uniformly
for fixed $\delta$. Otherwise take a subsequence on which all
$y_i$ and $\gamma_i/M$, $M=\max_i|\gamma_i|$, converge, say to
$y_i^*$ and $c_i$. The derivative of the phase divided by $M$
converges away from the poles to
$\sum_i c_i/(x+y_i^*)$. This rational function is nonzero because
the poles are distinct and $\max_i|c_i|=1$. Delete arbitrarily
short neighborhoods of its finitely many zeros. On the remaining
intervals the normalized derivative is bounded away from zero, its
derivative is bounded, and the amplitude has bounded variation.
One integration by parts gives $O(1/M)$ with a constant depending
on the deleted neighborhoods and $\delta$. Shrinking those
neighborhoods contradicts the choice of subsequence. Finally let
$\delta\downarrow0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{small}, first line]
For a list containing a zero, the quantity
$[\Ss |U|X^\Sigma |J_\rho|]_k$ is uniformly bounded by the amplitude
estimate above. Given $\eps>0$ it is at most $\eps$ for all large $X$
whenever $D_*$ or $\max|\gamma_i|$ exceeds a sufficiently large
constant. Otherwise a sequence would contradict Lemma~\ref{conduct}
or Lemma~\ref{osc}. These lists cost $O_k(\eps)$ in total after
restoring $X^{-\Sigma}$, by \eqref{greenmodel}. With both parameters
bounded there are only finitely many lists, each with $\Sigma>0$,
so their contribution tends to zero. Lemma~\ref{physical} now gives
\eqref{hyplocal}. Apply Proposition~\ref{parseval} with $\eta=1/54$
and the two implications following \eqref{transfer}. Finally
$\BA\subset\DD$ and $\dH\BA=1$ by Section~\ref{sec:dim}, so removing
both exceptional sets still leaves dimension one.
\end{proof}

\section{A shorter approximation using Dirichlet GRH}\label{sec:grh}

Here we need only the term for the pole. We retain the interval
$I=[X/L^{k+3},X]$ for $k=2$ or $3$ and state the extra hypothesis
explicitly.

\begin{lemma}\label{grh}
Assume that the nontrivial zeros of all primitive Dirichlet
$L$-functions have real part $1/2$. For $Q=X^{1/4}$,
\[
 \sup_{\theta\in\T}\left|
   \sum_{n\in I}(\Lambda(n)-H_{\mathbf 1,Q}(n))e(n\theta)
                  \right|\le X^{3/4+o(1)} .
\]
\end{lemma}

\begin{proof}
We start with a smooth weight $W(n/M)$ for
$W\in C_c^\infty((1/2,2))$ and
$X/(2L^{k+3})\le M\le 2X$. Choose a reduced fraction $a/b$ with
$1\le b\le\sqrt X$ and $\theta=a/b+\xi$ modulo one,
$|\xi|\le 1/(b\sqrt X)$, by Dirichlet approximation. Put
$H=1+M|\xi|$.

For a character $\chi$ modulo $b$ we have
\begin{align}
 &\sum_n \Lambda(n)\chi(n)W(n/M)e(n\xi)\notag\\
 &\qquad=\ind_{\chi\ {\rm principal}}\int_0^\infty W(t/M)e(t\xi)\,dt
           +O_W\big(\sqrt{MH}\log^2(2X)\big).
 \label{smoothtwist}
\end{align}
To verify it, passing to the inducing character costs $O(\log^2(2X))$
from powers of primes dividing the modulus. For the
primitive character use the explicit formula for a smooth test
function and the unit-interval zero count
$O(\log(2b(|u|+2)))$ at height $u$ \cite[Chapter 5]{IK}.
In detail, the Mellin transform is $M^s W_\xi^*(s)$ with
\[
        W_\xi^*(s)=\int W(x)e(M\xi x)x^{s-1}\,dx .
\]
Moving the integral of $-L'/L$ to $\Re s=-1/2$ gives the displayed
pole term and the negative sum over nontrivial zeros, each contributing
$M^{1/2+i\gamma}W_\xi^*(1/2+i\gamma)$ before the minus sign.
A possible residue at zero is $O_W(1)$. On the new line the
functional equation bounds the logarithmic derivative by
$O(\log(2b(|\Im s|+2)))$. For $|\Im s|>C H$ repeated integration
by parts gives $W_\xi^*(s)\ll_{A,W}(1+|\Im s|)^{-A}$ throughout
the strip $-1/2\le\Re s\le2$. Hence the new line costs
$O_W(M^{-1/2}H\log(2X))$.

For $|\gamma|\le C H$ the integral on the critical line is
$O_W(H^{-1/2})$. When $H$ is large, the phase
$2\pi M\xi x+\gamma\log x$ has second derivative of size
$\gg H$ if $|\gamma|\gg H$, and otherwise a first derivative of
size $\gg H$ for a sufficiently small threshold. The usual
second derivative bound or integration by parts gives the claim.
The zero count now gives \eqref{smoothtwist} after summing over
$O(H)$ unit intervals and using rapid decay on the rest.

Expand $e(an/b)$ on the units modulo $b$ in multiplicative
characters. The sum of absolute coefficients is at most $\sqrt b$
by Parseval, and the principal coefficient is $\mu(b)/\varphi(b)$.
Nonunits in the prime sum cost $O(\log^2(2X))$. It follows that
\[
 \sum_n\Lambda(n)W(n/M)e(n\theta)=
 \frac{\mu(b)}{\varphi(b)}\int W(t/M)e(t\xi)\,dt
                   +O_W(X^{3/4}\log^2(2X)),
\]
since $bMH=bM+bM^2|\xi|\ll X^{3/2}$.

In \eqref{Fchi} for $\mathbf 1$, expand $c_m$ in additive
characters. If $b\le Q$, the frequency $-a/b$ gives the same
integral by Poisson summation, with a rapidly decreasing error.
If $b>Q$, the displayed main term is $O(X^{3/4+o(1)})$.
All nonmatching frequencies have distance at least $1/(2bQ)$
from $-\theta$, since their distance from $-a/b$ is at least
$1/(bQ)$. Thus $M/(2bQ)\gg X^{1/4}/L^{k+3}$, so rapid Fourier
decay makes their total negligible even after summing absolute
coefficients, whose sum is at most $Q$.

Finally take a fixed smooth dyadic partition of unity, retaining
the $O(\log X)$ pieces meeting $I$. Restrict each to $I$ by Fourier
convolution at cost $O(\log X)$ in the supremum norm. This proves
the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{small}, second line]
Use $G_X=\ind_I H_{\mathbf 1,X^{1/4}}$.
Lemma~\ref{grh} and the divisor bound give \eqref{hypnorms}.
The single term of Lemma~\ref{physical} gives \eqref{hyplocal}
by \eqref{moment}. Proposition~\ref{parseval} with $\eta=1/4$
finishes the proof.
\end{proof}

\subsection*{Two small sets of allowed digits}

To illustrate the second line of Theorem~\ref{small}, let $K_A$
consist of the numbers whose continued fraction digits never exceed
$A$. Under the same Dirichlet hypothesis,
\[
 \dH(K_2\cap\Pp_2)=\dH K_2,\qquad
 \dH(K_4\cap\Pp_2\cap\Pp_3)=\dH K_4 .
\]
We include an elementary dimension check so that no numerical
estimate of a fractal dimension is needed.

Write $p_a(\theta)=(1+\theta)/((a+\theta)(a+1+\theta))$ for the
length ratios in Section~\ref{sec:dim}. After two digits
$\theta\le(A+1)/(A+2)$, by the recursion
$\theta\mapsto1/(a+\theta)$. For $A=2$,
\[
        p_1(\theta)^{1/2}+p_2(\theta)^{1/2}
             \ge (4/11)^{1/2}+(1/6)^{1/2}>1 .
\]
For $A=4$ the four ratios have the following componentwise
lower bounds, obtained directly from their formulas,
\[
 \begin{array}{c|cccc}
             &p_1&p_2&p_3&p_4\\ \hline
 0\le\theta\le1/2 &2/5&1/6&1/12&1/20\\
 1/2\le\theta\le5/6 &6/17&1/6&2/21&2/33 .
 \end{array}
\]
In each row the sum of the $3/4$ powers exceeds one.
For instance, rounding each power down to three decimals gives
sums at least $1.022$ and $1.010$, respectively, as is checked
by taking fourth powers.

By continuity, $\sum_{a\le A}p_a(\theta)^d\ge1$ uniformly in the
indicated ranges for some $d>1/2$ when $A=2$ and some $d>3/4$
when $A=4$. Give the first two digits uniform mass on the $A^2$
choices. From then on assign conditional masses proportional to
$p_a(\theta)^d$. A cylinder of length $r$ has mass $O_A(r^d)$,
where the constant covers the first two steps. Stop when the length first drops below
$r$. Each stopping cylinder has length at least $c_A r$ because
all allowed length ratios are bounded below. Hence only $O_A(1)$
of them meet an interval of length $r$, proving $\dH K_A\ge d$.
Both equalities now follow by deleting sets of strictly smaller
dimension.

\section*{What is still open}

For a specified badly approximable number the estimates on repeated
rows and the local averages still apply. The missing step is
\eqref{transfer} for its actual sequence of bases. Even for the golden
ratio, counting exceptional bases does not exclude the possibility
that those bases recur. The pair limit $2s$ for that multiplier and
Hauke's conjecture in full remain open here.

\paragraph{Acknowledgment.}
OpenAI Codex assisted with the research, calculations and writing.
Anthropic Claude reviewed the arguments and suggested ways to
simplify the proof of Lemma~\ref{most}.

\end{document}